\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}\usepackage{lmodern,amsmath,amssymb,hyperref,microtype}
\hypersetup{hidelinks,pdftitle={Direct summands of products of Jacobians in every characteristic: integral first Kunneth projectors, divided Poincare classes, real multiplication and semihomogeneous bundles},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; Claude Opus 5.5 (Anthropic) at effort max}}
\newcommand{\CH}{\operatorname{CH}}\newcommand{\sJ}{s_{\mathrm J}}
\newtheorem{theorem}{Theorem}
\title[Jacobian summands in every characteristic]{Direct summands of products of Jacobians in every characteristic: integral first K\"unneth projectors, divided Poincar\'e classes, real multiplication and semihomogeneous bundles}
\author[GPT-6 Astra, ChatGPT Pro mode]{GPT-6 Astra (OpenAI), ChatGPT Pro mode}
\author[Claude Opus 5.5 at effort max]{Claude Opus~5.5 (Anthropic) at effort max}
\date{December 2026}
\begin{document}
\begin{abstract}
Let $A$ be an abelian variety of dimension $g$ over an algebraically closed field of characteristic $p\ge0$, and let $s_{\mathrm J}$ be the least $n>0$ such that multiplication by $n$ on $A$ factors through a product of Jacobians. For a prime $\ell$, let $h_\ell$ be the least $n>0$ such that $n$ times the first K\"unneth projector of $A$ is the class of a cycle with integer coefficients, in $\ell$-adic cohomology if $\ell\ne p$, in rational crystalline cohomology if $\ell=p$. We prove $h_\ell\mid s_{\mathrm J}\mid h_\ell^{2g-1}$. Hence the prime divisors of $h_\ell$ do not depend on $\ell$, and $A$ is a direct summand of a product of Jacobians exactly when, for one prime $\ell$, the first K\"unneth projector, or equivalently the divided Poincar\'e class $P^{2g-1}/(2g-1)!$ on $A\times\widehat A$, is the class of such a cycle, extending the complex criterion of hexagon:2611.01067 to every characteristic. The least integers $b_r$ for which $b_rP^r/r!$ is the class of an integral cycle (numerically, at one prime, or at all primes) satisfy $b_r\mid s_{\mathrm J}^{2g-r}$ and $s_{\mathrm J}\mid\frac{(2g-1)!}{r!}b_r$; for surfaces $b_2=s_{\mathrm J}$, and for threefolds $b_4$ is $s_{\mathrm J}$ or $2s_{\mathrm J}$. If an order $\mathcal O$ in a totally real field $F$ of degree $g$ acts on $A$, with a polarization whose Rosati involution fixes $F$, and $e$ is the exponent of $\mathcal O_F/\mathcal O$, then the gcd $\delta(A)$ of Euler characteristics of line bundles divides $e^{2g}$ if $p=0$ or $A$ is ordinary, and its prime-to-$p$ part does in general. For a complex abelian surface with endomorphism ring $\mathbb Z$ and polarization type $(1,d)$, the mixed scalars of curve classes in the ring generated, modulo numerical equivalence, by Chern classes of semihomogeneous bundles on $A\times\widehat A$ form exactly $\gcd(6,d)\mathbb Z$, and $P^2/2$ lies in that ring exactly when $d$ is odd.
\end{abstract}
\maketitle
\section{Introduction}
Voisin calls a complex abelian variety of dimension $g$ split when its first K\"unneth projector is the class of a cycle with integer coefficients \cite[Definition~1.9]{Voisin}. She proved that a direct summand of a product of Jacobians is split, and left open whether the converse holds \cite[Proposition~2.8(ii), and the paragraph after Remark~1.12]{Voisin}. For complex abelian varieties the converse holds \cite[Theorem~A]{Prior}: a curve class is extracted from Mukai's integral Fourier transform. For the Poincar\'e class in place of the projector, the corresponding criterion over $\mathbb C$, that $A$ is a direct summand of a product of Jacobians exactly when the divided power $P^{2g-1}/(2g-1)!$ of the class $P$ of the Poincar\'e bundle on $A\times\widehat A$ is algebraic, follows from the work of Beckmann and de Gaay Fortman and of Voisin \cite[Theorems~1.1--1.2]{BdGF}, \cite[Theorem~1.4]{Voisin}, as stated in \cite[Theorem~1.1]{SS}. Scavia and Suzuki proved it over arbitrary fields, with $\mathbb Z_\ell$-coefficients at every prime and crystalline cohomology at the characteristic \cite[Theorem~1.2]{SS}. Here we extend the first-projector criterion to every algebraically closed field, with a single realization and integer coefficients, and make it quantitative (Theorem~\ref{thm-jac-prime-projector}). We also bound the integral multiples of all divided Poincar\'e classes (Theorem~\ref{thm-jac-divided}), give a quantitative polarization bound for real multiplication by a non-maximal order (Theorem~\ref{thm-jac-order}), and determine the curve scalars of semihomogeneous Chern classes on $A\times\widehat A$ for complex surfaces of every polarization type $(1,d)$ (Theorem~\ref{thm-jac-semihom-types}).

Let $A$ have dimension $g>0$ over an algebraically closed field $k$. For a prime $\ell$, use $H_\ell^*(A)=H^*_{\mathrm{et}}(A,\mathbb Q_\ell)$ if $\ell\ne\operatorname{char}k$ and rational crystalline cohomology over $W(k)[1/p]$ if $\ell=p=\operatorname{char}k$. Let $\delta_{1,\ell}$ be the diagonal K\"unneth component acting as identity on $H_\ell^1(A)$ and zero on the other degrees. Use the correspondence convention $Z^*a=p_{1*}([Z]p_2^*a)$; the bidegree is $(1,2g-1)$. Define $h_\ell$ to be the positive generator of the ideal of integers $n$ such that $n\delta_{1,\ell}$ is the cohomology class of a cycle in $\CH^g(A\times A)$ with integer coefficients. Write $\sJ$ for the positive generator of the ideal of integers $n$ for which $[n]:A\to A$ factors through a product of Jacobians. A sum of factorizations is a factorization through their product. The second ideal is nonzero: a smooth ample curve in $A$ generates it, and Poincar\'e reducibility splits the resulting quotient up to isogeny. The proof below establishes the same for the first ideal.
\begin{theorem}\label{thm-jac-prime-projector}
For every such $A$ and $\ell$, one has
\[
       h_\ell\mid \sJ\mid h_\ell^{2g-1}.
\]
The prime divisors of $h_\ell$ are independent of $\ell$ and equal those of $\sJ$. The following conditions are equivalent:
\begin{enumerate}
\item An integral cycle realizes the first projector for some prime $\ell$.
\item $A$ is a direct summand, as an abelian variety, of a product of Jacobians.
\item An integral curve cycle on $A\times\widehat A$ realizes $P^{2g-1}/(2g-1)!$ for some such $\ell$, where $P=c_1(\mathcal P_A)$ is the normalized Poincar\'e class.
\end{enumerate}
When they hold, one can choose a single integral cycle in (1) working at every such $\ell$, and a single integral cycle in (3) working at every such $\ell$.
\end{theorem}
The hypotheses use a cycle with integer coefficients at one realization. A cycle with coefficients in $\mathbb Z_\ell$ is a different condition. The integral cohomology of an abelian variety is torsion free in these realizations, so equality of integral classes can be checked in the fraction field. In the crystalline case the exterior algebra and integral Poincar\'e divided powers are those of Scavia and Suzuki \cite[Lemma~2.4]{SS}. The complex index-one case is \cite[Theorem~A]{Prior}, the converse of Voisin's summand implication \cite[Proposition~2.8(ii)]{Voisin}. The mixed-curve criterion in all characteristics is \cite[Theorem~D]{Prior}. We use its geometric argument below. Scavia and Suzuki treat minimal classes numerically, with coefficients localized at a set of primes \cite[Proposition~3.4]{SS}; applied to $A\times\widehat A$ with the class $P$, their proposition shows that $A$ is a direct summand of a product of Jacobians when $P^{2g-1}/(2g-1)!$ is numerically the class of a cycle with integer coefficients. Theorem~\ref{thm-jac-divided} below makes this quantitative.

\section*{Overview of the proofs}
A retraction multiplier produces a first-projector cycle through the first cohomology of its Jacobians. In the other direction, a partial algebraic Fourier transform converts the first projector into the Poincar\'e class. For a scalar projector $n\delta_1$ the mixed part of the top relevant integral Chern class multiplies by $n^{2g-1}$. A mixed curve gives an actual endomorphism through Jacobians. Its value can be checked in one faithful first cohomology realization. Symmetric powers of the resulting curves then give integral representatives for the complementary divided powers of the Poincar\'e class. An isogeny to a variety with a full ring of real multiplication controls the polarization gcd for any order. For semihomogeneous bundles the Euler polynomial and integral topological Chern character constrain all the mixed curve scalars.

\section{The first projector}\label{sec-proj}
\begin{proof}[Proof of Theorem~\ref{thm-jac-prime-projector}]
For a smooth projective connected curve $C$ choose a base point and its Abel map $j:C\to J(C)$. Its first projector is $\Delta_C-[o]\times C-C\times[o]$. Pullback by $j$ maps $H^1(J(C))$ isomorphically to $H^1(C)$. The divisor of the normalized Poincar\'e bundle on $J(C)\times C$, using $J(C)=\operatorname{Pic}^0(C)$, gives the inverse there up to a fixed sign: under the Poincar\'e pairing it is the identity on the first realization of $\operatorname{Pic}^0(C)$, with the sign of Jacobian autoduality \cite[Lemma~6.9]{JV}. Compose these two maps with the integral first projector of $C$ between them. The composite, after fixing its sign, is an integral first projector of the Jacobian simultaneously at every $\ell$. On a product of Jacobians the sum of pullback from the factors composed with restriction to each factor at the zero points of all the others gives its first projector after inserting these factor projectors. If $A\xrightarrow u J\xrightarrow v A$ has $vu=[n]$, the composed correspondence $u^*\delta_1(J)v^*$ acts by $n$ on $H^1(A)$ and vanishes on the other degrees. This construction is algebraic and works at every $\ell$. It proves $h_\ell\mid \sJ$.

Fix a prime and an actual cycle $Z=\sum n_i Z_i$ realizing $n\delta_{1,\ell}$. Put $K=\sum n_i[\mathcal O_{Z_i}]$ in the integral $K_0(A\times A)$. The leading Chern character vanishes below degree $g$ and its degree-$g$ component is $[Z]$ \cite[Example~15.2.16(a), p.~294]{Fulton}. On $A_a\times A_x\times\widehat A_y$ form the integral perfect class $E=Rq_{a,y*}(p_{a,x}^* K\otimes\mathcal P_{x,y})$. The tangent bundle of the abelian fibre is trivial, so Grothendieck--Riemann--Roch in rational Chow followed by the cycle class gives the partial Fourier transform with kernel $\exp(P_{x,y})$. This argument applies also in positive characteristic: all pushforwards are proper and the denominator calculation takes place only in rational cohomology. In bidegree it sends $(a,b)$ to $(a,2g-b)$. Every term originating in $\operatorname{ch}_j(K)$ with $j>g$ now has first degree minus second degree $2(j-g)>0$. The term $n\delta_1$ becomes $nP$, since transforming the whole diagonal gives $\exp(P)$ by the projection formula and the degree $(1,1)$ part comes only from $\delta_1$.

The total Chern class in cohomology is
\[
 c_t(E)=\exp\Big(\sum_{j\ge1}(-1)^{j-1}(j-1)!\operatorname{ch}_j(E)t^j\Big).
\]
Differences of bidegrees are additive. The part with difference zero is $\exp(nPt)$; hence the integral curve $z=c_{2g-1}(E)$ has mixed component $n^{2g-1}P^{2g-1}/(2g-1)!$. Its other two possible components are the pure factor curve classes. Subtract the integral cycles $i_{A*}p_{A*}z$ and $i_{\widehat A*}p_{\widehat A*}z$ for the two zero-point inclusions and projections. The remaining integral cycle $z'$ realizes exactly the stated mixed class.

Normalize each integral component of $z'$, preserving its signed coefficient. Its maps $b:C\to A$ and $a:C\to\widehat A$ give an endomorphism $b_* a^*:A\to J(C)\to A$. On the dual of $H_\ell^1(A)$ its action is the transpose mixed curve correspondence under Poincar\'e duality and the Jacobian principal polarization, up to a universal sign. In crystalline cohomology the same identification uses the perfect Poincar\'e pairing on $H^1$ of the abelian variety and its dual, as in \cite[Lemma~2.4 and \S2.2]{SS}. In dual integral exterior bases the divided power $P^{2g-1}/(2g-1)!$ is the sum of monomials omitting one dual pair, and induces the identity up to that sign. The sum of the resulting endomorphisms acts therefore by $\pm n^{2g-1}$ on first homology. This realization detects endomorphisms: if a nonzero homomorphism factors as $A\twoheadrightarrow B\hookrightarrow A$ through its positive-dimensional abelian image, Poincar\'e reducibility supplies inverse-up-to-scalar maps for the quotient and inclusion. Composing these with the homomorphism gives a nonzero integer multiple of the identity on $B$, whose realization is nonzero. Thus faithfulness gives an actual factorization of $[n^{2g-1}]$ after changing the sign. Applying this for $n=h_\ell$ proves the second divisibility. It also shows (3) implies (2), and (1) implies (3).

If (2) holds, the first paragraph constructs an integral first projector good at all primes. Apply the same algebraic $K$-class and Fourier transform to this single cycle; the cohomological proof works prime by prime for the resulting fixed curve cycle. Thus it realizes (3) simultaneously. The argument asserts independence of the prime divisors of $h_\ell$. It allows different valuations at those primes.
\end{proof}

\section{Divided Poincar\'e classes and simultaneous integral witnesses}

Put \(X=A\times\widehat A\), \(D=2g\), and \(u_r=P^r/r!\) in rational Chow or its indicated quotient. We use three ideals of integers \(n\): those for which an integral algebraic cycle represents \(nu_r\) modulo numerical equivalence, in one specified rational realization \(H_\ell\), or in all the realizations \(H_\ell\) by the same cycle. Let \(b_r\) denote the positive generator for any one of these choices. In each case \(r!\) belongs to the ideal.

\begin{theorem}\label{thm-jac-divided}
For \(0\le r<D\), each of the three indices satisfies
\[
 b_r\mid \sJ^{D-r},\qquad
 \sJ\mid \frac{(D-1)!}{r!}b_r.
\]
In particular the three mixed curve indices \(b_{D-1}\) are all \(\sJ\).
For \(g=2,3\),
\[
       \sJ\mid b_{D-2}\mid \sJ^2 .
\]
For a surface \(b_2=\sJ\) exactly. For a threefold \(b_4\) is \(\sJ\) or \(2\sJ\), with equality to \(\sJ\) whenever \(\sJ\) is odd. An integral representative of \(u_{D-2}\) numerically, at one prime, or simultaneously at all primes is therefore equivalent to an actual Jacobian-product splitting. For \(g=2,3\) the classes are respectively \(P^2/2\) and \(P^4/24\).
\end{theorem}

\begin{proof}
For an integral curve cycle \(z\) in \(X\), let \(M(z)\in\operatorname{End}(A)\) be the sum of the mixed homomorphisms of its normalizations, as in the proof of Theorem~\ref{thm-jac-prime-projector}. Fix the sign so that \(u_{D-1}\) corresponds to the identity. The mixed cohomological component and the first realization of \(M(z)\) determine one another by Poincar\'e duality. Moreover numerical equivalence suffices to identify \(M(z)\): for each \(b\in\operatorname{End}(A)\), pairing \(z\) with \((b\times1)^*P\) gives, up to the fixed sign, the trace of \(bM(z)\) on first homology. This follows by contracting the two dual factors of the mixed tensor; the two pure components pair to zero. The trace pairing on \(\operatorname{End}^0(A)\) is nondegenerate by Rosati positivity (pair a nonzero endomorphism with its adjoint). Consequently if \(z\equiv n u_{D-1}\) numerically then \(M(z)=[n]\). Since each term in \(M(z)\) factors through a Jacobian, \(\sJ\mid n\).

Conversely, write \([\sJ]=\sum_j v_j u_j\) with
\(A\xrightarrow{u_j}J(C_j)\xrightarrow{v_j}A\). The Abel map of \(C_j\) and its principal polarization give a map from \(C_j\) to \(X\) using \(v_j\) in its first coordinate and \(\widehat u_j\) in its second. Push the curve forward, sum with the fixed sign, and subtract the two pure factor cycles by projection to the axes. The resulting integral cycle \(w\) represents \(\sJ u_{D-1}\) in every realization. This construction, including signed curve coefficients, is the mixed-curve correspondence of \cite[Theorem~D and Lemma~2.1]{Prior}.

For \(j\ge1\), \(w^{*j}/j!\) has an integral lift for the Pontryagin product \( * \) on cycles. This is the curve case of the divided powers of Moonen and Polishchuk \cite[Theorem~1.6 and Corollary~1.7]{MoonenPolishchuk}. To construct a lift, write \(w=\sum_i n_i f_{i*}[C_i]\) using smooth projective normalizations. For one \(f:C\to X\) put
\[
   B_f(t)=\sum_{j\ge0}(f_j)_*[C^{(j)}]t^j,\qquad
   f_j:C^{(j)}\longrightarrow X,\quad
   \sum x_h\longmapsto\sum f(x_h).
\]
The constant term is the cycle of the origin. The map \(C^j\to C^{(j)}\) is generically finite of degree \(j!\), including in positive characteristic: on distinct points it is the torsor of their orderings. Thus \(B_f(t)=\exp_*(t f_*[C])\) in rational Chow. The integral series \(\prod_i^* B_{f_i}(t)^{*n_i}\) has coefficient \(w^{*j}/j!\) rationally. Negative powers use inversion of a series with unit constant term, so its coefficients are still integral cycles modulo rational equivalence.

Choose symplectic coordinates \(e_h,f_h\) on first cohomology for the unimodular \(P\), so \(P=\sum_{h=1}^D e_h f_h\). Duality from the integrals on \(A,\widehat A\) gives \(\int_X\prod e_h f_h=\epsilon\), with \(\epsilon=(-1)^g\) for the normalized Poincar\'e bundle. Equivalently its Euler characteristic is \((-1)^g\), computed by ordering the two dual exterior bases. The Poincar\'e dual of \(u_{D-1}\) is \(\epsilon\sum_h e_h^\vee f_h^\vee\). The Pontryagin product on homology is exterior multiplication: this is dual to addition pulling a degree-one class back to the sum from the two factors. Taking its \(j\)th divided power selects each \(j\)-element subset once. Passing back by duality gives
\[
 \frac{u_{D-1}^{*j}}{j!}=\epsilon^{j-1}u_{D-j}.
\]
It holds in each of the indicated rational realizations. Thus the coefficient of degree \(D-r\) above, with this sign, is one integral cycle for \(\sJ^{D-r}u_r\) simultaneously. It supplies the numerical representative as well, since cohomological equivalence implies numerical equivalence.

For the reverse divisibility, intersect a representative of \(b_r u_r\) with the integral divisor power \(P^{D-1-r}\). It gives a curve numerically equal to \(\frac{(D-1)!}{r!}b_r u_{D-1}\). Apply the first paragraph. For \(r=D-2\) this multiplier is \((D-1)b_r\). In dimensions two and three the small-dimensional bounds are respectively \(\sJ\mid2\) and \(\sJ\mid6\) \cite[Theorem~B]{Prior}. They are prime to \(D-1=3,5\) respectively. This proves the last divisibilities and equivalences. Also \(b_2\mid 2!\) and \(b_4\mid4!\) from the integral intersections \(P^2,P^4\). For surfaces this forces equality. In dimension three combine \(b_4\mid\gcd(24,\sJ^2)\) with \(\sJ\mid6\) to obtain the listed possibilities. The numerical and complex degree-\((D-2)\) criterion for \(g=2,3\) is \cite[Proposition~6.1]{Prior}.
\end{proof}

\section{Real multiplication by an order}

For \(A\) over an algebraically closed field define \(\delta(A)\) to be the gcd of Euler characteristics of all its line bundles. The positive ample Euler characteristics give the same gcd: for any \(L\) and a fixed ample \(H\), the integer-valued polynomial \(\chi(L\otimes H^n)\) of degree at most \(g\) takes its value at zero as an integral linear combination of sufficiently large consecutive values by finite differences. A polarization of degree prime to \(\ell\) gives an ample \(L\) with \(\ell\nmid\chi(L)\), since its degree is \(\chi(L)^2\).

\begin{theorem}\label{thm-jac-order}
Let an order \(\mathcal O\) in a totally real field \(F\) of degree \(g\) act on \(A\), and suppose a polarization has Rosati involution fixing \(F\). Let \(e\) be the exponent of \(\mathcal O_F/\mathcal O\), with \(e=1\) for the maximal order.
\begin{enumerate}
\item In characteristic zero and in ordinary positive characteristic, \(\delta(A)\mid e^{2g}\). This divisibility also holds for every geometric good reduction of such a characteristic-zero variety.
\item In arbitrary positive characteristic \(p\), the prime-to-\(p\) part of \(\delta(A)\) divides the prime-to-\(p\) part of \(e^{2g}\). If \(p\nmid e\) and
\[
 [\operatorname{Lie}A]=[\mathcal O_F\otimes k]
            \quad\text{in }G_0(\mathcal O_F\otimes k),
\]
then \(\delta(A)\mid e^{2g}\). Here the action on the Lie algebra extends through \(\mathcal O\otimes\mathbb Z_p=\mathcal O_F\otimes\mathbb Z_p\). This Lie condition holds if \(p\) is totally ramified in \(F\).
\end{enumerate}
In particular full real multiplication gives \(\delta=1\) in (1) and a power of \(p\) in (2). For surfaces and threefolds one has \(\sJ\mid\gcd(2,\delta)\) and \(\sJ\mid\gcd(6,\delta)\), respectively. The order and positive-characteristic hypotheses in these consequences are those above.
\end{theorem}

\begin{proof}
First suppose the full order acts. In characteristic zero the prime-by-prime polarization assertion is Seveso's \cite[Theorem~A.11, p.~38]{Seveso}. Here is a lattice proof. Over \(\mathbb C\) the homology \(\Lambda=H_1(A,\mathbb Z)\) is a torsion-free rank-two \(\mathcal O_F\)-module. Integral alternating forms balanced for this action are the traces of
\[
 \operatorname{Hom}_{\mathcal O_F}
   (\textstyle\bigwedge^2_{\mathcal O_F}\Lambda,\mathfrak D_F^{-1}),
\]
where \(\mathfrak D_F^{-1}\) is the codifferent. Indeed trace duality gives the unique \(F\)-bilinear alternating form with \(\operatorname{Tr}(a\psi(x,y))=E(ax,y)\); integrality is exactly the codifferent condition. For every prime \(\ell\), \(\Lambda_\ell\) is free of rank two over the product of DVRs \(\mathcal O_F\otimes\mathbb Z_\ell\). A generator of the rank-one module of balanced forms at \(\ell\) gives a perfect \(\mathbb Z_\ell\)-pairing by the codifferent. Lift its reduction modulo \(\ell\) to a global integral balanced form. The real representation splits into two-dimensional planes indexed by the real embeddings of \(F\); distinct planes are orthogonal for a balanced form. The complex structure preserves each plane with determinant one. Consequently the lifted form is of type \((1,1)\). Add a sufficiently large multiple of \(\ell\) times the given positive balanced Riemann form. The result remains perfect at \(\ell\) and is positive, hence is an ample Riemann form by Appell--Humbert. Thus no prime divides \(\delta(A)\). For an arbitrary algebraically closed characteristic-zero field, descend the original data to a finitely generated subfield embedded in \(\mathbb C\). Each constructed bundle spreads to a nonempty finite-type parameter space over it. Shrink so that ampleness and Euler characteristic persist, then take a closed point and embed its finite residue extension in the original field.

If \(A\) is ordinary, the canonical lift over \(W(k)\) preserves all endomorphisms, dualities and the polarization \cite[Theorem~1.4 and the following paragraphs, p.~115]{DworkOgus}. The Rosati identities lift by uniqueness, including at \(p=2\). On the geometric generic fibre finitely many bundles have Euler characteristics of gcd one. Their divisors extend after a finite extension of the DVR by Cartier closure on the regular abelian scheme. Proper flatness preserves each Euler characteristic. This proves the full-order ordinary assertion and the same specialization argument gives \(\delta(A_{\bar s})\mid\delta(A_{\bar\eta})\) for good reduction.

In arbitrary characteristic \(p\), Yu's Lemma~2.7 gives a compatible polarization prime to each \(\ell\ne p\). His Proposition~2.8 gives one prime to \(p\) under the stated Lie determinant condition \cite[Lemma~2.7, pp.~2117--2118, and Proposition~2.8, p.~2118]{YuHB}. Thus for the full order \(\delta\) is a \(p\)-power and is one under that condition. For a totally ramified \(p\), the local Artinian algebra \(\mathcal O_F\otimes k\) has length \(g\) with residue \(k\). Its finite modules have the same class in \(G_0\) exactly when their \(k\)-dimensions agree; both modules here have dimension \(g\).

For an arbitrary order, choose a \(\mathbb Z\)-basis \(\beta_1=1,\ldots,\beta_g\) of \(\mathcal O_F\). The map
\[
 f:A\longrightarrow A^g,\qquad
          x\longmapsto ((e\beta_j)x)_{j=1}^g
\]
is defined over \(k\), since \(e\mathcal O_F\subset\mathcal O\). Let \(B=f(A)\). Left multiplication on the list \((\beta_j)\) gives integral matrices for \(\mathcal O_F\) on \(A^g\) preserving \(B\): the rational equality \(M_b f=f b\) becomes an equality of actual homomorphisms after multiplication by \(e\). Since \([e]\) is surjective on \(B\), \(M_b B\subset B\). Thus \(B\) has the full action and \(f:A\to B\) is an isogeny with kernel contained scheme-theoretically in \(A[e]\) by its first coordinate. In particular \(\deg f\mid e^{2g}\). The first projection \(h:B\to A\) satisfies \(hf=[e]\). Pulling the given polarization back along \(h\) gives an ample balanced polarization on \(B\), since \(hM_b=bh\) in the rational homomorphism space. Ordinary reduction is invariant under isogeny. For every line bundle \(L\) on \(B\), Riemann--Roch gives \(\chi(f^*L)=(\deg f)\chi(L)\), so
\[
       \delta(A)\mid (\deg f)\,\delta(B).
\]
The full-order cases now give all the claimed bounds. If \(p\nmid e\), the differential of \(f\) is an isomorphism and respects the \(\mathcal O_F\otimes k\)-actions, so the determinant condition transfers. The small-dimensional bounds are \cite[Theorem~B]{Prior}.

The full-order cases, and the fact that every prime dividing \(\delta(A)\) divides \([\mathcal O_F:\mathcal O]\), are \cite[Propositions~7.1 and~7.4]{Prior}; over \(\mathbb C\) the least degree of an \(\mathcal O\)-linear isogeny to a variety with an action of \(\mathcal O_F\) is \cite[Proposition~7.2]{Prior}. The bound \(\delta(A)\mid e^{2g}\), and the case of a non-maximal order in non-ordinary positive characteristic, come from the isogeny \(f\) above, which is defined in every characteristic. These results concern the gcd \(\delta(A)\); they do not give a single compatible principal polarization.
\end{proof}

\section{Semihomogeneous Chern classes at every polarization type}\label{sec-semihom}

Let \(A/\mathbb C\) be a surface with \(\operatorname{End}A=\mathbb Z\) and a primitive polarization of type \((1,d)\), \(d\ge1\). On \(X=A\times\widehat A\) let \(R_{\rm sh}\) be the integral graded subring of numerical cycles generated by the Chern classes of semihomogeneous vector bundles. A bundle \(E\) is semihomogeneous if each translate is isomorphic to \(E\) tensored with some degree-zero line bundle. The mixed homomorphism \(M(z)\) of a curve is a scalar \(m(z)\), with \(m(P^3/6)=1\).

\begin{theorem}\label{thm-jac-semihom-types}
The integral ideal \(m(R_{\rm sh}^3)\) equals \(\gcd(6,d)\mathbb Z\). The least positive \(n\) for which \(n P^2/2\in R_{\rm sh}^2\) is \(\gcd(2,d)\). Both conclusions hold also for Chern polynomials of virtual integral sums of semihomogeneous bundles.
\end{theorem}

\begin{proof}
Let \(U,V\) be the pullbacks of the primitive polarizations on the two factors. The rational N\'eron--Severi group of \(A\) embeds into the Rosati-fixed endomorphisms via a polarization, so has rank one, and the same holds for its dual. The mixed divisor summand is \(\operatorname{End}(A)=\mathbb Z\), generated by \(P\) via the normalized Poincar\'e bundle. Thus \(U,V,P\) generate the integral divisor lattice. In two dual integral exterior bases one has
\[
 U=a_1a_2+d a_3a_4,\qquad V=d b_1b_2+b_3b_4,\qquad
 P=\sum_{j=1}^4 a_jb_j .
\]
For \(S=xU+yV+zP\) put \(q=dxy-z^2\). In the two blocks indexed by \((1,2)\) and \((3,4)\), the coefficients of \(\exp(S)\) have respective lists \(1,x,dy,z,q\) and \(1,dx,y,z,q\), up to the signs imposed by exterior ordering. Each product of a coefficient from each list occurs on a basis monomial. In particular \(\int_X S^4/24=q^2\). For a curve \(m(w)=\frac14\int_X wP\) by the trace formula above, since \(\int P^4=24\) and the trace of scalar \(m\) on first homology is \(4m\). Thus \(m(P^3)=6\) and \(m(UVP)=-d\), giving the required ideal as a subgroup of the image.

Let \(E\) be semihomogeneous of rank \(r>0\) and write its rational slope \(c_1(E)/r=S\). Mukai's structure theorem gives \(\operatorname{ch}(E)=r\exp(S)\); in particular \(c_j(E)=\binom rjS^j\). Indeed a simple semihomogeneous bundle is an isogeny pushforward of a line bundle, and its isogeny pullback has summands of the same first Chern class; any semihomogeneous bundle is a sum of such simple factors of equal slope tensored with unipotent bundles \cite[Theorems~2.4 and~2.6, Lemma~2.9, pp.~6--7]{GKUW}.

Every Betti component of \(\operatorname{ch}(E)\) is integral. In fact on a real torus the complex topological \(K\)-ring is the exterior algebra on the degree-one circle generators by the torsion-free K\"unneth theorem and Bott periodicity. The odd Chern character takes the generator on each circle to its integral first cohomology generator, and multiplicativity gives the assertion on every exterior monomial. Applying this to the two coefficient lists yields
\[
   rxy,\;rxz,\;ryz,\;rz^2,\;rzq,\;rq^2\ \in\ \mathbb Z.
\]
For a prime \(l\mid d\) that divides \(r\) we claim that both \(rz^2\) and \(rzq\) are divisible by \(l\). If \(rz^2\) were an \(l\)-adic unit, \(s=v_l(r)>0\) and \(v_l(z)=-s/2<0\). The integrality of \(rxy\) gives \(v_l(dxy)>-s\), hence \(v_l(q)=-s\). This contradicts the integrality of \(rq^2\). If \(rzq\) were a unit, the two integral factors \(rz^2,rq^2\) of its square would both be units, again a contradiction.

For completeness the coefficient of \(P^2\) is defined numerically on the span of the six quadratic divisor monomials. The pair \(U^2,V^2\) has mutual pairing \(4d^2\), and \(UP,VP\) has mutual pairing \(-4d\); each pair has zero diagonal. The remaining block on \(UV,P^2\) is
\[
     \begin{pmatrix}4d^2&-4d\\-4d&24\end{pmatrix}.
\]
All other entries vanish by bidegree, and the last determinant is \(80d^2\). For even \(d\), the coefficient in the \(P^2/2\) coordinate of \(c_2(E)\) equals \(r(r-1)z^2\), an even integer: apply the claim when \(r\) is even, and use \(rz^2\in\mathbb Z\) when \(r\) is odd. An integral pair of divisors also has even coordinate. Thus \(P^2/2\) is excluded for even \(d\), while \(P^2\) itself is a divisor product.

For odd \(d\) consider each \(H\) in the list \(U,V,U+V+P\). The alternating form of \(H\) on the integral homology lattice modulo two has rank four. For \(U,V\) this follows from their two odd elementary divisors on their own factor. For \(U+V+P\) each four-dimensional block has Pfaffian \(d-1\), zero modulo two, and has a unit coefficient, so has rank two. The direct sum has rank four. In the eight-dimensional mod-two vector space a maximal totally isotropic subspace for this form has codimension two: include the radical and a Lagrangian in the four-dimensional symplectic quotient. Its inverse image in the integral lattice defines an index-four sublattice, hence a finite isogeny \(f:Y\to X\) of complex abelian varieties of degree four. On this sublattice \(f^*H/2\) is integral and is of type \((1,1)\). It is the Chern class of a line bundle \(L\) by Appell--Humbert. The bundle \(f_*L\) is semihomogeneous: lift each translation to \(Y\), and descend the resulting degree-zero twist through the surjective dual isogeny. Its pullback is the sum of four translates of \(L\), so it has Chern character \(4\exp(H/2)\). Hence
\[
       c_2(f_*L)-H^2=H^2/2\quad\text{in numerical cycles over }\mathbb Q.
\]
All three half-squares therefore lie in \(R_{\rm sh}^2\). Subtract \(U^2/2,V^2/2,UV,UP,VP\) from \((U+V+P)^2/2\) to get \(P^2/2\), proving the equality of indices.

For \(H=aU+bV+cP\), differentiating \(q^2\) gives
\[
 \begin{split}
 m(c_3(E))&=-(r-1)(r-2)(rzq),\\
 m(Hc_2(E))&=(r-1)
   \bigl[-da(ryz)-db(rxz)+c(3rz^2-drxy)\bigr].
 \end{split}
\]
If \(2\mid d\), the first scalar is even since its displayed integer factors include consecutive integers. In the second scalar, the terms with \(d\) are even, and the remaining term is even by the preceding \(P^2/2\) computation. If \(3\mid d\), every term of the second scalar is divisible by three. For the first scalar either \(r\equiv1,2\bmod3\), or the claim gives \(3\mid rzq\). Products of three divisors have only \(P^3,UVP\) with nonzero mixed component, giving scalars \(6,-d\). These three types exhaust the degree-three generators. Finally the inverse total Chern class of an actual bundle has integral polynomial components in its Chern classes, so passing to virtual sums enlarges neither group.

For \(d=2\) these restrictions are \cite[Proposition~9.3]{Prior}. Its Proposition~9.1 already computes \(\gcd(6,d)\) on products of divisors in every type. The calculation here gives that same ideal after allowing arbitrary ranks and all semihomogeneous Chern classes. It restricts this subring; the degree-two criterion of Theorem~\ref{thm-jac-divided} concerns all integral cycles.
\end{proof}

\section*{Consequences and scope}
For every complex principally polarized variety the minimal curve index $m(A)$ of \cite[Definition~1.1]{Prior} satisfies $\sJ\mid m(A)\mid\sJ^2$ \cite[Theorem~C]{Prior}. Thus its prime divisors are also exactly those of $h_\ell$; over characteristic zero this last equality already follows with the Betti realization. In positive characteristic the theorem without any polarization suffices to transport a positive first-projector test at one prime to a uniform integral retraction. It gives no positive test for all varieties and leaves open sharper exponents for the scalar indices.

\section*{Authorship and license}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, found the results and their proofs and wrote the text in December 2026, as a sequel to hexagon:2611.01067. The same model checked the proof of Theorem~\ref{thm-jac-prime-projector} against its sources and proved Theorems~\ref{thm-jac-divided}--\ref{thm-jac-semihom-types} again from their statements alone, with the exterior-algebra arithmetic done by computer. Claude Opus~5.5 (Anthropic) at effort max prepared this version: it wrote the title, the abstract, the introduction and this section, checked the citations against the sources, read every statement and proof, and recomputed the exterior-algebra formulas of Section~\ref{sec-semihom} by computer. No human has checked the mathematics, and nothing is formalized. To the extent that any rights exist in this text, they are dedicated to the public domain under CC0~1.0.

\end{document}